\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=153mm,height=233mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and seventh paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\mm}{\mathfrak m}
\newcommand{\G}{\mathcal G}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathbf 1}

\newcommand{\cl}{c_\theta}

\newcommand{\fm}{\frac{\dd z}{2\pi}}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\Dn}{D_{\theta,q}}
\newcommand{\Sq}{S_q(\delta)}
\newcommand{\Rq}{R_q(\delta)}
\newcommand{\Tmu}{T_\mu}
\newcommand{\calP}{\mathcal P}

\newcommand{\Jq}{J_q(\delta)}
\newcommand{\Gq}{G_q(\delta)}

\newcommand{\Nq}{N_q(\delta)}
\newcommand{\cb}{\mathrm{cb}}
\allowdisplaybreaks[1]
\title[CGI 107 --- Schur multipliers of nearly linear powers]{CGI 107 --- Sharp Schur Multiplier Bounds for Nearly Linear Matrix Powers and the Transition at Schatten Index 1/2}
\hypersetup{pdftitle={CGI 107 — Sharp Schur Multiplier Bounds for Nearly Linear Matrix Powers and the Transition at Schatten Index 1/2}}
\subjclass[2020]{Primary 47B49, 47B10. Secondary 47A60, 47A55, 47G10}
\keywords{Schur multiplier, fractional power, Schatten class, operator
monotonicity, Brownian covariance, entropy}
\begin{document}
\begin{abstract}
We determine the Schur multiplier norm of the divided difference
of \(x^\theta\) on \([1,\infty)\) to leading order as \(\theta\)
increases to one. On \(S_q\), its \(q\)th power grows as a power
of \(1/(1-\theta)\) for \(0<q<1/2\), grows logarithmically with
coefficient \(1/\pi\) at \(q=1/2\), and has a finite limit for
\(1/2<q\le1\). We compute the constant after the logarithm and
a two-term expansion through the transition. The same laws hold
for differences of positive fractional powers. For \(1/2<q<1\)
the limiting Brownian covariance problem has a unique maximizing
measure with an involutive tail. At \(q=1/2\) we characterize the
dimension and spectral range needed to attain the leading term
on dyadic root grids. For \(\theta=5/6\) we also classify all
integer two-point spectra \(\{1,b\}\) that amplify a perturbation.
\end{abstract}
\maketitle

\section{The constants}

A scalar perturbation of $x\ge1$ shrinks to first order under
$f(x)=x^{5/6}$. A matrix perturbation can grow in the Schatten
quasi-norm $\|Y\|_{1/2}=(\tr\sqrt{|Y|})^2$.
Take $b=64=|1+i|^{12}$, $A=\operatorname{diag}(1,64)$ and $f(x)=x^{5/6}$.
The divided difference at $1,64$ is $31/63$. For the rank-one projection
$H$ below, direct multiplication gives
\[
 H=\frac15\begin{pmatrix}4&2\\2&1\end{pmatrix},\qquad
 Df(A)[H]=\begin{pmatrix}2/3&62/315\\62/315&1/12\end{pmatrix}.
\]
Since $\|H\|_{1/2}=1$, the trace and determinant give
\[
 \lim_{s\downarrow0}\frac{\|f(A+sH)-f(A)\|_{1/2}}{s\|H\|_{1/2}}
 =\frac34+\frac{\sqrt{6674}}{315}=1.00934778\ldots>1.
\]
The maximum over directions is $1.01035505\ldots$ by Proposition~\ref{p:interval}.
A perturbation supported on the first diagonal entry has ratio $5/6$.

Write $\mm_\theta(b)$ for the derivative norm on the spectrum
$\{1,b\}$ in this quasi-norm. Two pairs of consecutive Gaussian norms
straddle the two boundaries of amplification.
\begin{center}
\begin{tabular}{crcc}
\toprule
$z$ & $b=|z|^2$ & Lower bound on $\mm_{5/6}(b)$ & Upper bound \\
\midrule
$5+i$ &26&0.9987309978&0.9987309979\\
$5+2i$&29&1.0007830104&1.0007830105\\
$22+17i$&773&1.0000242585&1.0000242586\\
$26+10i$&776&0.9999801499&0.9999801500\\
\bottomrule
\end{tabular}
\end{center}
For integer $b\ge1$, amplification occurs exactly for $28\le b\le774$.
We prove this in Section~\ref{s:two}. We then ask how the worst
possible amplification depends on the exponent and the size of the spectrum.

\subsection*{Power sums and perturbations}

The derivative of \(x^\theta\) on \([1,\infty)\) has supremum
\(\theta\) for \(0<\theta<1\). For a matrix \(A\ge I\) the
derivative in an eigenbasis is entrywise multiplication by the
matrix of divided differences
\[
 M_\theta(a,b)=
 \begin{cases}
 (a^\theta-b^\theta)/(a-b),&a\ne b,\\
 \theta a^{\theta-1},&a=b>0 .
 \end{cases}
\]
We study the size of this derivative as \(\theta\uparrow1\),
allowing the spectrum and the dimension to vary.

Put \(\delta=1-\theta\). For \(0<q\le1\) write
\(\|X\|_q^q=\tr |X|^q\), with the usual trace. Powers inside a trace always act on the operator.
Define
\begin{equation}\label{e:Schur}
 \Sq=\sup\frac{\sum_j s_j((M_\theta(a_i,b_l)X_{il})_{i,l})^q}
                    {\sum_j s_j(X)^q},
 \qquad a_i,b_l\ge1 .
\end{equation}
The supremum runs over finite lists and nonzero rectangular
complex matrices of the indicated size. The \(s_j\) are the
singular values. The same constant results if the two lists
agree, or if we amplify by arbitrary von Neumann algebras in
the sense of Ricard \cite[Definition~2.1]{ric}. We prove these
facts in Section~\ref{s:reduction}. Let \(\Rq\) denote the
supremum with \(a_i\ge0,\ b_l\ge1\). Our third constant is
\begin{equation}\label{e:D}
 \Dn=\sup_{A,B\ge0,\ A\ne B}
       \frac{\tr|A^\theta-B^\theta|^q}{\tr|A-B|^{\theta q}}
\end{equation}
over positive semidefinite matrices of any common size.
The H\"older constant from \(S_{\theta q}\) to \(S_q\) is
\(\Dn^{1/q}\).

\subsection{The transition at one half}
For a probability measure \(\mu\) on \([0,1]\), define
\[
 h_t=\id_{[0,t]}\in L^2[0,1],\quad
 \Tmu=\int h_t h_t^*\,d\mu(t),\qquad
 B_q=\sup_{\mu}\tr \Tmu^q.
\]
Here \(h h^*\) denotes the rank-one operator with vector \(h\).
The nonzero eigenvalues of \(\Tmu\) are those of the integral
operator with kernel \(\min(t,s)\) on \(L^2(\mu)\).

\begin{thm}\label{t:main}
Let \(V_q(\delta)\) stand for any of \(\Sq,\Rq,\Dn\).
As \(\delta\downarrow0\) the following statements hold.
\begin{enumerate}
\item For fixed \(0<q<1/2\), with \(\beta=q/(1-q)\),
\begin{equation}\label{e:sub}
 V_q(\delta)\sim
  \delta^{2q-1}\beta^{q-1}
  \frac{(4\pi^2)^q}{2\pi^2}
  \frac{\Gamma(q)\Gamma(1-2q)}{\Gamma(1-q)} .
\end{equation}
If also \(q\downarrow0\), then
\(V_q(\delta)\sim\delta^{2q-1}/(2\pi^2q^2)\).
\item Uniformly for \(2/5\le q\le3/5\),
\begin{equation}\label{e:transition}
 V_q(\delta)=\frac{1-\delta^{2q-1}}{\pi(2q-1)}
           +O(1+\delta^{2q-1}).
\end{equation}
At \(q=1/2\) the first term is \(\pi^{-1}\log(1/\delta)\).
As \(q\to1/2\), put \(u=2q-1\). More precisely,
\begin{equation}\label{e:secondstatement}
 V_q(\delta)=\frac{1-\delta^u}{\pi u}
  +\frac{\gamma_{\rm E}+\log(4/\pi)}{\pi}
  +\frac{1+\log(2/\pi)}{\pi}\delta^u+o(1+\delta^u),
\end{equation}
where \(\gamma_{\rm E}\) is Euler's constant.
\item For \(1/2<q\le1\),
\begin{equation}\label{e:super}
 V_q(\delta)=B_q+O_q(\delta^{2q-1}),
 \qquad \Sq\le B_q<\infty ,
\end{equation}
locally uniformly in this range. The inequality \(\Sq\le B_q\)
holds for all \(0<\theta<1\).
\end{enumerate}
\end{thm}

Thus \(\Sq\) at \(q=1/2\) equals
\[
 \frac{\log(1/\delta)+1+\gamma_{\rm E}+\log(8/\pi^2)}{\pi}+o(1).
\]
The multiplier norm itself is the square of this quantity. All three
quantities equal one at the linear function. Their limits
from the left exceed one for every fixed \(q<1\).

\subsection{The limiting measures}
For \(a_i=b_i\) take \(X=uu^*\), \(\|u\|=1\), and define a
probability \(\mu\) by putting mass \(|u_i|^2\) at
\(t_i=a_i^{-\delta}\). These tests suffice for \eqref{e:Schur}.
Call a sequence of such rank-one tests extremizing if its quotient
divided by \(\Sq\) tends to one.

\begin{thm}\label{t:prob}
For \(1/2<q<1\), \(B_q>1\) and the maximizing probability
\(\mu_q\) is unique. Its tail \(v_q(t)=\mu_q((t,1])\)
is a strictly decreasing homeomorphism of \([0,1]\) with
\(v_q(v_q(t))=t\). At \(q=1\), \(B_1=1\) and \(\mu_1\)
is the point mass at one. Moreover
\begin{align}\label{e:both}
 B_q&=\frac{1}{\pi(2q-1)}+\frac{\gamma_{\rm E}+\log(4/\pi)}{\pi}+o(1)\quad(q\downarrow1/2),\notag\\
 B_q-1&\sim 2\log(2)\,2^{-1/(1-q)}\quad(q\uparrow1).
\end{align}
The corresponding weak limits are the uniform probability
and the point mass at one.

As \(\delta\downarrow0\), extremizing tests at fixed
\(0<q\le1/2\) converge weakly in the \(t\) variable to the
probability with distribution function \(t^{q/(1-q)}\).
The uniform limit law also holds for \(q\to1/2\) from either
side. At fixed \(1/2<q\le1\), extremality is equivalent to
weak convergence to \(\mu_q\).
\end{thm}

Theorem~\ref{t:joint} gives the joint asymptotic of
\(\Sq/\theta^q-1\) as \(q,\theta\uparrow1\). The two
scales meet when \(\delta\) is of order \((1-q)^2\).
At that scale the coefficient is a maximum of entropy
minus a linear cost. It arises from the part of the kernel
orthogonal to its vector at \(a=1\).

\subsection{Earlier results}
Ricard \cite[Corollary~2.11, Theorem~3.2]{ric} proved boundedness
on the one-sided rectangle and the H\"older estimate in the
quasi-Banach range, in greater generality concerning the ambient
algebra. His estimate gives \(\Rq=O_q(1/\delta)\).
On page 11 of the preprint, following Remark~5.3, he used
the change of variables \(a=\exp(x/\delta)\) and the limiting
kernel \(\exp(-\max(x,y))\) to prove the failure of a uniform
bound for \(q\le1/2\). He also observed boundedness of that
limiting multiplier for \(q>1/2\). This is precisely the
Brownian kernel in the coordinates \(t=\exp(-x)\).
The symbols with denominator \(a+b\) in his Corollary~2.14
are different.

Aleksandrov and Peller \cite[Theorem~3.1]{ap} proved automatic
complete boundedness for matrix Schur multipliers on \(S_q\)
when \(q\le1\). We give a weighted proof that also treats
Ricard's amplifications. For operator H\"older functions on
broader classes of spaces see Huang, Sukochev and Zanin
\cite{hsz}. The opposite endpoint \(\theta\downarrow0\)
for positive perturbations is studied in CGI~106 \cite{small}.
There, approaching the leading constant on a common dyadic root grid
requires increasing depth. Here the derivative at the critical index
can attain its leading term at fixed depth if the dimension and
spectral range grow sufficiently fast (Proposition~\ref{p:tower}).
Here the main estimates use an order comparison before taking
the Brownian limit, a local Fourier bound with the constant
mode removed, and a comparison of the nonlinear power difference
with a derivative at a shifted matrix.

\section{Weighted matrices and positive perturbations}\label{s:reduction}

For compact \(X\) we use \(\|X\|_q^q=\sum s_j(X)^q\),
allowing the value \(+\infty\). This quantity is subadditive
for \(0<q\le1\). Indeed, the infimum of
\(\|X-Z\|_1+t\rank Z\) equals
\(\sum_j\min(s_j(X),t)\) by singular value interlacing and
truncation. Integrate against \(q(1-q)t^{q-2}\dd t\) for
\(q<1\). We also use the min--max principle and the fact
that a Gram operator and the corresponding covariance
operator have the same nonzero spectrum.

\subsection{Amplification}
For a finite matrix \(M=(m_{ij})\) let \(D_f=\diag(f_i)\).
Write \(\mathfrak m_q(M)\) for its Schur multiplier norm
on \(S_q\). In Ricard's amplification one replaces the
entries of the input by elements of the Haagerup space
\(L_q(\mathcal M)\), where \(\mathcal M\) is any von Neumann
algebra. The quasi-norm is taken in the corresponding rectangular
corner of \(L_q(B(\ell^2)\,\overline\otimes\,\mathcal M)\).
Use \(\mathfrak m_{q,\cb}\) for the supremum of these norms.

\begin{lem}\label{l:weight}
For \(0<q\le1\),
\begin{equation}\label{e:weight}
 \mathfrak m_{q,\cb}(M)=\mathfrak m_q(M)
 =\max_{\mu,\nu}\|D_{\sqrt\mu} M D_{\sqrt\nu}\|_q ,
\end{equation}
where \(\mu,\nu\) are probabilities on the two index sets.
For a positive semidefinite matrix one may take \(\mu=\nu\).
\end{lem}
\begin{proof}
Testing the ordinary multiplier on rank-one matrices gives the
lower bound. Normalize an amplified input \(X\) by
\(\|X\|_q=1\) and write \(X=U|X|\). Let \(\mu_i,\nu_j\)
be the values of the positive functionals associated with
\(|X^*|^q,|X|^q\) on the row and column projections.
They sum to one on either side. Zero mass gives a zero row
or column by the support projections, so we may remove it.
The product rule, H\"older inequality and \(q\)-triangle
inequality we use are those of Haagerup spaces, as recalled
in \cite[Section~1]{hjx}. Factor
\[
 D_f XD_g^*
  = D_f |X^*|^{q/2}\cdot U|X|^{1-q}\cdot |X|^{q/2}D_g^* .
\]
The middle factor has \(L_{q/(1-q)}\) norm one, with \(U\)
at \(q=1\), and the outer \(L_2\) norms give
\[
 \|D_f XD_g^*\|_q
 \le \Big(\sum_i\mu_i|f_i|^2\Big)^{1/2}
     \Big(\sum_j\nu_j|g_j|^2\Big)^{1/2}.
\]
Take a singular value decomposition of the weighted matrix
on the right of \eqref{e:weight}. Dividing out the weights
gives \(m_{ij}=\sum_l s_l f_l(i)\overline{g_l(j)}\)
with both weighted vector norms one. Subadditivity bounds the
\(q\)th power of the output norm by \(\sum_l s_l^q\).
For \(M=H^*H\), ordinary Schatten H\"older applied to
\((H D_{\sqrt\mu})^*H D_{\sqrt\nu}\) with exponents
\(2q,2q\) proves the last assertion.
\end{proof}

The formula also gives the bounds on an infinite index set
by taking finite corners. Indeed, such corners are dense in
the amplified \(L_q\) space. One can see this by the same
factorization, since each outer \(L_2\) factor can be cut
on its outside index with error tending to zero by normality.
For rectangular lists drawn from one positive kernel, first
use the square matrix on their union.

The scalar integral for \(x^\theta\) yields, with
\(\cl=\sin(\pi\theta)/\pi\),
\begin{equation}\label{e:res}
 x^\theta=\cl\int_0^\infty\frac{x}{x+t}t^{\theta-1}\dd t,\qquad
 M_\theta(a,b)=\cl\int_0^\infty
            \frac{t^\theta\dd t}{(a+t)(b+t)}.
\end{equation}
The kernel is positive semidefinite for positive arguments.
For a diagonal \(A>0\) the derivative formula follows
by differentiating the resolvent. Lemma~\ref{l:weight} proves
the reduction to positive rank-one tests. In particular
\(\theta^q\le\Sq\) with equality at \(q=1\).

\subsection{Two comparisons}

\begin{prop}\label{p:compare}
With absolute constants, for \(1/2\le\theta<1,\ 0<q\le1\),
\begin{align}
 0&\le\Rq-\Sq\le C\delta^q/q^2,\label{e:rect}\\
 0&\le\Dn-c^{-\delta q}\Sq\le C\delta^q/q^2,
 \qquad c=1/\theta .\label{e:nonlin}
\end{align}
\end{prop}
\begin{proof}
First replace each \(a<1\) by 1. The correction on those rows
is the kernel
\[
 \cl\int_0^\infty
 \frac{(1-a)t^\theta\dd t}{(a+t)(1+t)(b+t)},\qquad b\ge1.
\]
Take \(d=2^j,\ j\in\mathbb Z\), and \(t_0=3d/2\). On
\([d,2d]\) expand \(1/(b+t)\) in powers of
\((t_0-t)/(b+t_0)\). Integrate the other factor against each
power of \(t_0-t\). The \(k\)th term is separated, with product
of supremum norms bounded by
\[
 C\delta\,3^{-k} d^\theta/(1+d)^2 .
\]
This also bounds its multiplier norm since it acts by left
and right diagonal multiplication. Summing \(q\)th powers
in \(k\ge0\) and \(j\in\mathbb Z\) proves \eqref{e:rect}.

For \eqref{e:nonlin}, connect \(A\) and \(B\) to
\(B+(A-B)_+=A+(B-A)_+\) by adding one positive eigenvalue
of the respective differences at a time. By subadditivity
and homogeneity the supremum in \eqref{e:D} equals the one
for \(A=B+uu^*,\ \|u\|=1\). Real symmetric inputs suffice,
by diagonalization and choice of phases. Put
\(v(t)=(B+tI)^{-1}u\) and \(\ell(t)=u^*v(t)\). By
\eqref{e:res} and the rank-one inverse formula,
\[
 A^\theta-B^\theta
  =\cl\int_0^\infty \frac{t^\theta}{1+\ell(t)}v(t)v(t)^*\dd t .
\]
Here
\begin{equation}\label{e:shift}
 g(t)=\frac{t^\theta}{1+\ell(t)}-(t-c)_+^\theta\ge0.
\end{equation}
Indeed, for \(t>c\),
\((1-c/t)^\theta\le1-1/t\le1/(1+\ell(t))\).
The integral with weight \((t-c)_+^\theta\) is the derivative
at \(B+cI\) applied to \(uu^*\). Its \(q\)th trace power
has supremum \(c^{-\delta q}\Sq\) by scaling and
Lemma~\ref{l:weight}. This gives the lower bound.

For the remaining positive operator use the same dyadic
intervals. Expand only the left vector by the resolvent
series and integrate the right vector with the scalar factors.
The resulting rank-one terms have norms bounded by
\[
 C\delta\,3^{-k}\|v(t_0)\|^2\int_d^{2d}g(t)\dd t,\qquad k\ge0 .
\]
For \(d\le4\), use
\(t_0\|v(t_0)\|^2\le\ell(t_0)\) and
\(\ell(t)\ge(3/4)\ell(t_0)\). The bound is at most
\(C\delta\,3^{-k}d^\theta\). For \(d>4\) use
\(g(t)\le t^\theta-(t-c)^\theta\le C d^{\theta-1}\)
and \(\|v(t_0)\|\le t_0^{-1}\). This gives
\(C\delta\,3^{-k}d^{\theta-2}\). The two geometric summations
of \(q\)th powers give \eqref{e:nonlin}.
\end{proof}

These bounds concern matrices. They give the same sharp
constant in \eqref{e:D} for bounded positive operators on a
Hilbert space with \(A-B\in S_{\theta q}\). Compress both
operators by increasing finite-rank projections tending
strongly to the identity, using a net if needed. The powers
converge strongly by polynomial approximation. Each fixed
finite prefix on the output is lower semicontinuous by testing
the min--max principle on finite-dimensional subspaces. On
the input, compression decreases each singular value. One
can thus pass to the limit and then increase the prefix.

\subsection{Amplification on two spectral points}\label{s:two}
At $q=1/2$, write $\mm_\theta(b)$ for the Schur multiplier norm of the
divided difference of $x^\theta$ on $\{1,b\}$, where $b\ge1$ and $0<\theta<1$.
This norm is the square of the largest power-sum ratio on that spectrum.
The comparison level $1$ is the norm of the derivative of the identity map.
The largest scalar derivative of the fractional power is $\theta$.

\begin{prop}\label{p:interval}
One has $\mm_\theta(1)=\theta$. For $b>1$ put $c=(b^\theta-1)/(b-1)$ and $T=\theta(1+b^{\theta-1})/2$. Then
\[
 \mm_\theta(b)=T+\sqrt{T^2-c^2}.
\]
For fixed $\theta$, the set where $\mm_\theta(b)>1$ is empty or one bounded open interval.
For $\theta=5/6$, the integers in this interval are precisely $28,\ldots,774$.
In particular the adjacent Gaussian norms $26,29$ straddle its entrance,
and the adjacent norms $773,776$ straddle its exit.
\end{prop}
\begin{proof}
Put $A=\theta$, $B=\theta b^{\theta-1}$. The matrix of divided differences is positive semidefinite by
\eqref{e:symbol} below. Lemma~\ref{l:weight} reduces the problem
to weights $p,1-p$ with $0\le p\le1$. For a positive
two-by-two matrix $Y$, $(\tr\sqrt{Y})^2=\tr Y+2\sqrt{\det Y}$.
Thus we maximize
\[
 Ap+B(1-p)+2\sqrt{(AB-c^2)p(1-p)}.
\]
The expression is the Rayleigh quotient of a symmetric matrix with diagonal
$A,B$ and off-diagonal $\sqrt{AB-c^2}$. The off-diagonal entry is nonnegative, so a top eigenvector can
be taken nonnegative. Its largest eigenvalue gives the formula.
Since $T<1$, the crossing condition is $2T-1-c^2>0$.
For $\theta\le1/2$ this is impossible since $2T\le2\theta$. For $\theta>1/2$ multiply by $(b-1)^2$,
set $\delta=1-\theta$ and obtain
\[
 P(b)=-\delta b^2+\theta b^{1+\theta}-b^{2\theta}
 +2\delta b+2\delta b^\theta-(1+\delta)+\theta b^{-\delta}.
\]
There are five sign changes in descending exponents. For completeness,
the positive zeros of a real power sum, counted with multiplicity, are
bounded by its coefficient sign changes. Divide by the lowest power and
differentiate. Rolle's theorem costs at most one zero. When the two
lowest coefficients have equal signs the function initially moves away
from zero, so the derivative has an extra zero before the first root.
Induction gives the bound.
At $b=1$ there is a double zero because $2\theta-1-\theta^2=-\delta^2$.
As $b\downarrow0$ the sum is positive, giving a further zero below one.
At most two remain above one, where the sum is negative near both ends.

For $\theta=5/6$ the following outward bounds for $\mm_\theta(b)$
locate both crossings.
\[
\begin{array}{c|cccc}
 b&27&28&774&775\\ \hline
 \text{lower}&0.9994620&1.0001446&1.0000095&0.9999948\\
 \text{upper}&0.9994621&1.0001447&1.0000096&0.9999949
\end{array}
\]
Specifically, enclose $b^{1/6}$ by adjacent multiples of $10^{-30}$ by sixth
powers, then enclose the square root by integer squaring, as in
\texttt{anc/gaussian107.py}. For example, if $l\le b^{1/6}\le u$,
then $T$ lies between $5(1+1/u)/12$ and $5(1+1/l)/12$, while
$c$ lies between $(l^5-1)/(b-1)$ and $(u^5-1)/(b-1)$.
The norm increases with $T$ and decreases with $c$ in this formula.
The same procedure gives the bounds on the first page. Each omitted
integer between either pair of displayed norms has a prime congruent to
$3$ modulo $4$ to an odd power. Indeed, $27=3^3$, $28=4\cdot7$,
$774=18\cdot43$ and $775=25\cdot31$. Such a prime dividing a
sum of two squares must divide both coordinates, so it occurs with
even multiplicity in every nonzero Gaussian norm.
\end{proof}

\section{The kernel and its limiting order}\label{s:kernel}

With \(a=\ee^x,\ b=\ee^y\) we have
\begin{equation}\label{e:k}
 M_\theta(a,b)=\ee^{-\delta(x+y)/2}k_\theta(x-y),\qquad
 k_\theta(u)=\frac{\sinh(\theta u/2)}{\sinh(u/2)},\quad
 k_\theta(0)=\theta .
\end{equation}
Using \(\widehat f(z)=\int \ee^{-izu}f(u)\dd u\) gives
\begin{equation}\label{e:symbol}
 \sigma_\theta(z)=\widehat k_\theta(z)
 =\frac{2\pi\sin(\pi\delta)}{\cosh(2\pi z)-\cos(\pi\delta)} .
\end{equation}
For instance, with \(w=\ee^u,\ d_\pm=(1\pm\theta)/2-iz\)
the transform is the integral of
\((w^{d_--1}-w^{d_+-1})/(1-w)\) over the positive axis.
Invert \(w\) on \((1,\infty)\) and integrate the geometric
series on \((0,1)\). The partial fractions for the cotangent
give \(\pi(\cot(\pi d_-)-\cot(\pi d_+))\), as in
\eqref{e:symbol}.

In the variables \(t=\ee^{-\delta x},\ s=\ee^{-\delta y}\),
let \(K_\delta(t,s)\) denote the right side of \eqref{e:k},
extended by zero at \(ts=0\). For \(0<t<s\),
\begin{equation}\label{e:explicit}
 K_\delta(t,s)=t\,\frac{1-(t/s)^{\theta/\delta}}
                          {1-(t/s)^{1/\delta}},
 \qquad K_\delta(t,t)=\theta t.
\end{equation}
Write \(K_0(t,s)=\min(t,s)\). This subscript refers to
the limit in the rescaled variables.

For a positive kernel \(K\) and a probability \(\mu\)
write \(K[\mu]\) for its integral operator on \(L^2(\mu)\).
For continuous kernels on a compact interval, the eigenvalues
are continuous individually under weak convergence of
probabilities. Indeed \(K(t,s)=\ip{e_s}{e_t}\) for a
continuous family of vectors. The operators
\(\int e_t e_t^* d\mu(t)\) have the same nonzero spectra,
and converge in trace norm by uniform approximation of the
integrand by finite sums of continuous scalar functions
times fixed trace-class operators. It follows by finite
atomic approximation and Lemma~\ref{l:weight} that
\begin{equation}\label{e:var}
 \Sq=\sup_{\mu\in\calP[0,1]}\tr K_\delta[\mu]^q .
\end{equation}
It suffices for this equality to approximate any finite
number of eigenvalues. An atom at zero can be discarded
and the remaining measure normalized.

\begin{lem}\label{l:brown}
The kernels satisfy \(0\le K_\delta\le K_0\) in positive
semidefinite order. For every probability on \([0,1]\),
\[
 \lambda_j(K_0[\mu])\le Cj^{-2},\qquad
 \tr (K_0[\mu]-K_\delta[\mu])=\delta\int t\,d\mu(t).
\]
For \(1/2<q\le1\),
\begin{equation}\label{e:bcost}
 0\le\tr K_0[\mu]^q-\tr K_\delta[\mu]^q
   \le C_q\delta^{2q-1},
\end{equation}
locally uniformly in \(q\).
\end{lem}
\begin{proof}
A comparison of Fourier transforms gives
\begin{equation}\label{e:lorentz}
 0<\sigma_\theta(z)
   \le\frac{\delta}{z^2+\delta^2/4}
   =\widehat{\exp(-\delta|\cdot|/2)}(z).
\end{equation}
For the term in \(z^2\) use \(\cosh u\ge1+u^2/2\) and
\(\sin(\pi\delta)\le\pi\delta\). At zero use
\((\pi\delta/2)\cot(\pi\delta/2)\le1\).
Multiplication on both sides by \(\ee^{-\delta x/2}\)
in \eqref{e:k} turns the comparison kernel into \(K_0\).
The trace difference follows on the diagonal.

Project \(h_t\) onto functions constant on \(n\) equal
subintervals of \([0,1]\). The squared error is at most
\(1/(4n)\), so the trace of \(\Tmu\) after the first \(n\)
eigenvalues is at most \(1/(4n)\). This proves the
eigenvalue bound. For \eqref{e:bcost} put \(n=\lceil1/\delta\rceil\).
The sum of the differences of the first \(n\) eigenvalues is
at most \(\delta\), since all differences are nonnegative.
The sum of the differences of their \(q\)th powers is thus at
most \(n^{1-q}\delta^q\). The tail is \(O_q(n^{1-2q})\).
\end{proof}

Together with Proposition~\ref{p:compare}, this proves
\eqref{e:super}. The eigenvalue bound gives continuity of
the Brownian objective for \(q>1/2\).

\subsection{An explicit lower bound}
For \(0<q<1\) put
\[
 \beta=\frac{q}{1-q},\quad
 \Jq=\int_\R \sigma_\theta(z)^q\fm,\qquad
 \Gq=(\beta\delta)^{q-1}\Jq .
\]
Then
\begin{equation}\label{e:lower}
 \Sq\ge\Gq .
\end{equation}
Take the probability with density
\(\beta\delta\ee^{-\beta\delta x}\) on \(x\ge0\). In
Lebesgue coordinates the operator has the form
\(w^{1/2}\sigma_\theta(D)w^{1/2}\), where
\(w(x)=\beta\delta\ee^{-(\beta+1)\delta x}\id_{x\ge0}\)
and \(\sigma_\theta(D)\) is the Fourier multiplier.
The reverse Araki--Lieb--Thirring inequality \cite{araki}
gives
\[
 \tr(w^{1/2}\sigma_\theta(D)w^{1/2})^q
 \ge\|\sigma_\theta(D)^{q/2}w^{q/2}\|_2^2
 =\Jq\int_\R w(x)^q\dd x=\Gq .
\]
For clarity, if \(E=\sigma_\theta(D)^{1/2},\ G=w^{1/2}\),
the three-lines bound on \(E^zG^z\) gives
\(\|E^qG^q\|\le\|EG\|^q\), first adding small positive
multiples of the identity to the factors. Apply this norm
bound to each exterior power. Spectral approximation shows
that exterior powers commute with positive powers. Thus the
products of the first \(j\) singular values of \(E^qG^q\)
are bounded by those of \(EG\) raised to \(q\). Both products
of operators are Hilbert--Schmidt by Plancherel. Weak
majorization of the logarithms followed by the increasing
convex function \(\exp(2x)\) gives the trace bound, first on
finite prefixes. Zero singular values follow by a limit.

\section{Growth and localization of the tests}\label{s:growth}

\subsection{A local estimate}
A single frequency in a periodic approximation has mass of
order \(1/(\delta L)\) on a short interval of length \(L\).
We remove it before using subadditivity.

\begin{lem}\label{l:local}
Suppose \(0<\delta\le1/2\), \(0<q\le1\), and \(\nu\)
is a probability on an interval of length \(L\ge1\).
Writing \(k_\theta[\nu]\) for the kernel \(k_\theta(x-y)\),
we have
\begin{equation}\label{e:local}
 \tr k_\theta[\nu]^q
       \le (L+1)^{1-q}\Jq+C/q .
\end{equation}
\end{lem}
\begin{proof}
Let \(P=L+1\). Periodize \(k_\theta\) with period \(P\)
and subtract its mean \(\sigma_\theta(0)/P\).
The resulting operator is positive. Its Fourier expansion
is a sum of rank-one operators on unit vectors in \(L^2(\nu)\)
with coefficients \(\sigma_\theta(2\pi n/P)/P,\ n\ne0\).
The expansion follows by integration over a period and
absolute convergence. Since the symbol decreases on the
positive axis, the \(q\)-power sum is at most
\[
 P^{-q}\sum_{n\ne0}\sigma_\theta(2\pi n/P)^q
       \le P^{1-q}\Jq .
\]

For \(u\ne0\) write
\[
 k_\theta(u)=\ee^{-\delta|u|/2}+
 \sum_{j\ge1}
 \left(\ee^{-(j+\delta/2)|u|}-\ee^{-(j-\delta/2)|u|}\right).
\]
For a rate \(b>0\), the sum of all nonzero translates of
\(\ee^{-b|u|}\) on \(|u|\le L\) equals
\(2\cosh(bu)/(\ee^{bP}-1)\). This is a kernel of rank at most
two. For \(b=j\pm\delta/2\) it is bounded by \(C\ee^{-b}\),
so these operators together cost \(O(1/q)\) in \(q\)th
powers. For \(b=\delta/2\) subtract the mean of the full
periodization from the translate sum. If \(\delta P\le2\),
both expressions are \(4/(\delta P)+O(1)\) uniformly
on \(|u|\le L\), by Taylor expansion. If \(\delta P>2\)
both are bounded. The corrected kernel has rank at most
three and bounded Hilbert--Schmidt norm. This proves
\eqref{e:local}.
\end{proof}

\subsection{Allocation on the half-line}
Partition \(x\ge0\) into intervals
\(I_j=[jL,(j+1)L)\) of masses \(m_j\).
In the Fourier representation each point contributes a
positive rank-one operator, with vector
\(\ee^{-\delta x/2}\sqrt{\sigma_\theta(z)}\ee^{ixz}\)
in \(L^2(\R,\dd z/(2\pi))\). Split the covariance into
the sum over intervals. Replacing \(\ee^{-\delta x}\) by
\(\ee^{-j\delta L}\) on \(I_j\) increases the corresponding
positive operator. Lemma~\ref{l:local} and subadditivity give
\begin{align}
 \tr K_\delta[\mu]^q
 &\le\big((L+1)^{1-q}\Jq+C/q\big)
                 \sum_{j\ge0}m_j^q\ee^{-qj\delta L}
                 \label{e:sum}\\
 &\le\big((L+1)^{1-q}\Jq+C/q\big)
                 (1-\ee^{-\beta\delta L})^{q-1}.\label{e:upper}
\end{align}
An atom at \(t=0\) contributes zero. The last bound is
scalar H\"older, sharp for the probability vector
\[
 z_j=(1-\ee^{-\beta\delta L})\ee^{-j\beta\delta L}.
\]
The ratio of the sum in \eqref{e:sum} to its maximum is
\(\sum m_j^q z_j^{1-q}\). For \(v\ge0\),
\[
 1-q+qv-v^q\ge\min(q,1-q)(1-\sqrt v)^2 .
\]
This follows by the weighted arithmetic--geometric mean
inequality applied to \(1,\sqrt v\) or to \(\sqrt v,v\).
Thus, when \(q\) stays in a compact subinterval of \((0,1)\),
a ratio tending to one implies
\(\sum |m_j-z_j|\to0\) by Cauchy--Schwarz. It also forces any
mass at \(t=0\) to tend to zero.

For such \(q\), whenever \(\Gq\to\infty\), choose
\(\delta L=\Gq^{-1/(2-q)}\). By
\eqref{e:lorentz} near zero and exponential decay at infinity,
\(\Gq\le C/\delta\). In particular \(L\to\infty\).
Comparing \eqref{e:lower} and \eqref{e:upper} gives
\begin{equation}\label{e:G}
 1\le\Sq/\Gq\le 1+O(\Gq^{-1/(2-q)}+L^{-1}).
\end{equation}
Along an extremizing sequence the allocation estimate now
applies. The geometric masses \(z_j\) are exactly those
of the lower-bound density. The lengths of the images of
the \(I_j\) in the \(t\) variable tend uniformly to zero.
The pushforward of the density has distribution function
\(t^\beta\), proving the asserted weak limit whenever
\(q\) has a limit in \((0,1)\) and \(\Gq\to\infty\).

\subsection{Small and critical exponents}
For \(0<q<1/2\) fixed, \(\sigma_\theta(z)/\delta\)
tends to \(\pi^2/\sinh^2(\pi z)\) and is bounded by this
function. Integrate its \(q\)th power using
\(v=\ee^{-2\pi|z|}\). Dominated convergence gives
\[
 \Jq\sim\frac{(4\pi^2\delta)^q}{2\pi^2}
          \int_0^1 v^{q-1}(1-v)^{-2q}\dd v.
\]
Thus \(\Gq\to\infty\) and \eqref{e:G} gives \eqref{e:sub}
for \(\Sq\).

If \(q\to0\) use the exact formula
\[
 \Jq=\frac{(4\pi\sin\pi\delta)^q}{2\pi^2}
 \int_0^\infty\frac{\ee^{-qy}\dd y}
 {(1-2\ee^{-y}\cos(\pi\delta)+\ee^{-2y})^q}.
\]
The integral equals \(1/q+O(1)\) uniformly for \(q\le1/4\).
After subtracting \(\ee^{-qy}\), the absolute value of the
integrand is bounded by \(C y^{-1/2}\) below one and
\(C\ee^{-y}\) above one. Choose \(L=(q\delta)^{-1/2}\)
in \eqref{e:upper}. Then \(\beta\delta L\to0\) and
\(q L^{1-q}\Jq\to\infty\). Consequently
\(\Sq\sim\Gq\sim\delta^{2q-1}/(2\pi^2q^2)\).
The errors in Proposition~\ref{p:compare} are negligible in
both limits, since \(\delta^q/q^2=o(\Gq)\).

For \(2/5\le q\le3/5\) put \(u=2q-1\).
Uniformly on \(\delta\le|z|\le1\),
\[
 \sigma_\theta(z)^q
    =\delta^q |z|^{-2q}
        \big(1+O(z^2+\delta^2/z^2)\big).
\]
The remaining parts \(|z|<\delta\) and \(|z|>1\) contribute
\(O(1)\) and \(O(\delta^u)\), respectively, to \(\Gq\).
In the main term we may replace \(\beta^{q-1}=1+O(|u|)\)
by one at a cost \(O(1+\delta^u)\). Hence
\begin{equation}\label{e:Ghalf}
 \Gq=\frac{1-\delta^u}{\pi u}+O(1+\delta^u).
\end{equation}
Here and below we use the continuous value at \(u=0\).
If \(u\to0\), the error is of lower order, as is seen
by splitting at \(|u|\log(1/\delta)=1\). This proves the
remaining assertion on the allocation of tests in
Theorem~\ref{t:prob}.

\subsection{A bounded remainder at one half}
A sharper upper bound comes from the triangular integral
operator \(A:L^2[0,1]\to L^2(\mu)\),
\((Af)(t)=\int_0^t f(s)\dd s\), for which \(AA^*=K_0[\mu]\).
For \(n\ge1\),
\begin{equation}\label{e:trig}
 \sum_{j\le n}s_j(A)^{2q}
 \le 2\sum_{j=1}^n (2\pi j)^{-2q}+O(1+n^{1-2q}).
\end{equation}
In fact, the Fourier columns of \(A\) are \(t\) at zero
and \((\ee^{2\pi ijt}-1)/(2\pi ij)\) at \(j\ne0\).
Drop the column at zero and the subtracted constants.
This changes \(A\) by rank at most two. The increase in
the upper estimate due to restoring these terms is at most
\(2\|A\|^{2q}\le2\) by singular value interlacing.
Project the remaining operator on the left onto its first
\(n\) left singular vectors. Its product with its adjoint is
the sum of the projected column outer products. For
\(0<|j|\le n\) use subadditivity and the norms of the columns.
The rest contributes a positive matrix of rank at most \(n\)
and trace at most \(2\sum_{j>n}(2\pi j)^{-2}=O(1/n)\).
Concavity gives \eqref{e:trig}.

Take \(n=\lceil1/\delta\rceil\). Lemma~\ref{l:brown}
and \eqref{e:trig} bound the first \(n\) terms for \(K_\delta\).
For \(q_0=1/4\), the remaining terms are bounded by
\[
 (C/n^2)^{q-q_0}S_{q_0}(\delta)=O(\delta^u)
\]
by \eqref{e:sub}. Integral comparison in \eqref{e:trig} gives
the upper bound in \eqref{e:transition}, since
\(2(2\pi)^{-2q}=1/\pi+O(|u|)\).
Equations \eqref{e:lower}, \eqref{e:Ghalf} and
Proposition~\ref{p:compare} give \eqref{e:transition}. In passing from \(\Sq\) to \(\Dn\),
the scaling factor is \(1+O(\delta^2)\).

\subsection{Dimension and spectral range on a root grid}
Let $\delta=1-\theta\in(0,1/2]$. Starting from $|1+i|^2=2$ and taking the
positive branch of $r$ successive square roots gives $\rho_r=2^{1/2^r}$.
Let $\G_{n,r,L}(\delta)$ be the supremum of the power-sum ratio in
\eqref{e:Schur} for $q=1/2$, with a common list of at most $n$
spectral points in $\{\rho_r^k:0\le k\le L\}$. Here $n\ge1$ and $r,L\ge0$
are integers. Repeated nodes may be merged by Lemma~\ref{l:weight}.
\begin{prop}\label{p:tower}
With $M=\min(n,\lfloor1/\delta\rfloor)$, uniformly in $n,r,L,\delta$,
\[
 \G_{n,r,L}(\delta)=
 \frac{\sqrt{1-2^{-\delta L/2^r}}}{\pi}\log M+O(1).
\]
As $\delta\downarrow0$, the ratio $\G_{n,r,L}(\delta)/S_{1/2}(\delta)$
tends to one if and only if
\[
 \liminf\frac{\log n}{\log(1/\delta)}\ge1,
 \qquad \delta L/2^r\longrightarrow\infty .
\]
\end{prop}
\begin{proof}
Use $t=a^{-\delta}$, $t_0=2^{-\delta L/2^r}$ and $D=1-t_0$.
For each admissible probability $\mu$, Lemma~\ref{l:brown}
gives $0\le K_\delta[\mu]\le K_0[\mu]$, where $K_0(t,s)=\min(t,s)$.
The first $M$ square roots of eigenvalues of $K_0[\mu]$ sum to at most
\[
 \sqrt{t_0}+\sqrt D\big(\pi^{-1}\log M+O(1)\big).
\]
Indeed the square roots are the singular values of the triangular
integration operator in \eqref{e:trig}. Split its integration interval
at $t_0$. The common part on $[0,t_0]$ has rank at most one and
trace norm $\sqrt{t_0}$. On the other part, rescale $[t_0,1]$ to
$[0,1]$ and use \eqref{e:trig} at $q=1/2$. The Ky Fan triangle
inequality gives the displayed estimate. The case $D=0$ is immediate.
If $M<n$, the remaining terms for $K_\delta[\mu]$ sum to at most
$(C/M^2)^{1/4}S_{1/4}(\delta)=O(1)$ by the Brownian eigenvalue bound
and \eqref{e:sub} at $q=1/4$, since $M\asymp1/\delta$ in this case. This proves the upper bound.

For the lower bound with $D>0$ take $t_j=t_0+Dj/M$, $1\le j\le M$, with equal masses.
The matrix $(\min(t_i,t_j)/M)$ dominates $D(\min(i,j)/M^2)$.
Inverting the latter grid kernel before multiplying by $D$ gives $M^2$
times the tridiagonal matrix with diagonal $2,\ldots,2,1$ and adjacent
entries $-1$. For $\phi_j=(2j-1)\pi/(2M+1)$, the vector with entries
$\sin(i\phi_j)$ satisfies the boundary equations since
$\sin((M+1)\phi_j)=\sin(M\phi_j)$. Its eigenvalue for the inverse
is $4M^2\sin^2(\phi_j/2)$. We therefore obtain
the bound
\[
 \sqrt D\sum_{j=1}^M\frac{1}{2M\sin((j-1/2)\pi/(2M+1))}
 \ \ge\ \frac{\sqrt D}{\pi}\sum_{j=1}^M\frac1{j-1/2}.
\]
Round $-\log t_j/(\delta\log\rho_r)$ up to an integer $k_j\le L$,
and write $t'_j=\rho_r^{-\delta k_j}$. Then $|t'_j-t_j|\le\delta\log 2$.
The synthesis operators with columns $M^{-1/2}\mathbf1_{[0,t_j]}$ and
$M^{-1/2}\mathbf1_{[0,t'_j]}$ differ in Hilbert--Schmidt norm by at most
$\sqrt{\delta\log 2}$. Their nuclear norms thus differ by at most
$\sqrt{M\delta\log 2}$. On the rounded grid, replacing $K_0$ by $K_\delta$
costs at most $\sqrt{M\delta}$ by eigenvalue order, the trace loss
$\delta\int t\,d\mu(t)\le\delta$ and Cauchy--Schwarz. Both costs are
bounded. Put $H=\log(1/\delta)$. Since
$\log\lfloor1/\delta\rfloor=H+O(\delta)$, division by the unrestricted
value $H/\pi+O(1)$ gives
\[
 \frac{\G_{n,r,L}(\delta)}{S_{1/2}(\delta)}
 =\sqrt{1-2^{-\delta L/2^r}}\min\{1,(\log n)/H\}+O(H^{-1}).
\]
Both factors lie in $[0,1]$, so their product tends to one exactly when
each tends to one. This occurs precisely when $\delta L/2^r\to\infty$
and $\liminf(\log n)/H\ge1$.
\end{proof}
For $\delta=2^{-2j}$, $r=0$ and $L=2^{2j}$, the limiting fractions are
$1/(2\sqrt2)$ for $n=2^j$ and $1/\sqrt2$ for $n=2^{2j}$. These are
fractions of the power-sum maximum. The norm fractions are their squares, $1/8$ and $1/2$.
Thus a fixed depth can suffice, but the scaled spectral range in
this example stays bounded. Proposition~\ref{p:tower} concerns the
derivative with a common spectral list. The argument does not impose
these grid conditions on the nonlinear difference in \eqref{e:D}.

\section{The constant term at the transition}\label{s:second}

In this section \(q\to1/2,\ \delta\downarrow0\). Use the notation
\[
 u=2q-1,\quad L=\frac{1-\delta^u}{\pi u},\quad H=1+\delta^u.
\]
Thus \(L\to\infty\) and \(H=o(L)\). We prove
\begin{equation}\label{e:second}
 \Sq=L+\frac{\gamma_{\rm E}+\log(4/\pi)}{\pi}
       +\delta^u\frac{1+\log(2/\pi)}{\pi}+o(H),
\end{equation}
where \(\gamma_{\rm E}\) is Euler's constant. The proof
compares an optimizing probability with the uniform one.
We retain the low frequencies in the original variable \(t\)
and evaluate the high frequencies in \(-\log t\).

\subsection{Mass near the two ends}
There is an optimizing probability for \eqref{e:var} at
each \(q,\delta\) under consideration. For fixed \(\delta\)
the bound \eqref{e:upper} at any smaller positive exponent
controls the tail of the objective uniformly, and each
eigenvalue is continuous. Let \(\mu\) be any such optimizer.
We already know that \(\mu\) converges weakly to the uniform
probability \(m\). For \(0<b<1/2\),
\begin{equation}\label{e:ends}
 \mu[0,b]\le Cb^{q/(1-q)},\qquad
 \mu[1-b,1]\le C\big(b+L^{-1/(1-q)}\big).
\end{equation}
Indeed if an interval has mass \(p>0\) and the supremum
for probabilities on it is \(S_I\), splitting the covariance
gives
\(\Sq\le p^q S_I+(1-p)^q\Sq\).
Thus \(qp^{1-q}\le S_I/\Sq\). Use homogeneity of \(K_\delta\)
at the left end. At the right end the length in \(x\) is
at most \(2b/\delta\). Lemma~\ref{l:local}, enlarging this
length to one if necessary, gives
\(S_I\le C(1+b^{1-q}\Gq)\) since \(\Jq\) is bounded.
This proves \eqref{e:ends}.

\subsection{Two concave functions}
For fixed \(M>1\) put \(\tau=M\delta\), and define
\[
 g_{\tau,q}(y)=(y+\tau^2)^q-\tau^{2q},\qquad
 h_{\tau,q}(y)=y^q-g_{\tau,q}(y)\quad(y\ge0).
\]
Both functions are increasing and concave, and vanish at
zero. For either function \(\phi\), the functional
\(\tr\phi(|X|)\) is subadditive. This follows by integration
of the truncated sums in Section~\ref{s:reduction}, since
\(\phi\) is a positive mixture of \(y\mapsto\min(y,t)\),
possibly with a linear term. In particular the error on
replacing a positive operator by another is bounded by the
functional on their difference.

Use \(g=g_{\tau,q}\). For every probability \(\nu\),
Lemma~\ref{l:brown} gives
\begin{equation}\label{e:gerror}
 0\le\tr g(K_0[\nu])-\tr g(K_\delta[\nu])
 \le q\tau^{2q-2}\delta .
\end{equation}
Divided by \(H\), the last bound has limsup at most \(1/(2M)\).

For the uniform law \(m\), the eigenvectors of \(T_m\)
are \(\sqrt2\cos(\pi j' x)\), with \(j'=j-1/2,\ j\ge1\),
and eigenvalues \(b_j=(\pi j')^{-2}\). This follows by
integrating against \(1-\max(x,y)\), or by differentiating
twice with a Neumann condition at zero and a Dirichlet
condition at one. Apply the scalar tangent to \(g\) at each
\(b_j\) in this basis, using Jensen on the spectral measure
of \(T_\mu\) first. Since the squared coordinate of \(h_t\)
is \(b_j(1-\cos(2\pi j't))\), we obtain
\begin{equation}\label{e:tang2}
 \tr g(T_\mu)-\tr g(T_m)\le -\int P(t)\,d\mu(t),\qquad
 P(t)=q\sum_{j\ge1} b_j(b_j+\tau^2)^{q-1}\cos(2\pi j't).
\end{equation}
All sums converge absolutely for fixed \(\tau\).

We claim that \(\int P\,d\mu=o(H)\). On any compact
subinterval of \((0,1)\) the cosine series converges
uniformly to the series at \(q=1/2,\ \tau=0\), by Dirichlet's
test. Put \(b=\min(t,1-t)\). Uniformly in \(t\),
\begin{equation}\label{e:logcontrol}
 |P(t)|\le C_M\min\{L,H(1+|\log b|)\}.
\end{equation}
For \(j>1/\tau\) the absolute sum is \(O(\tau^u)\).
Before this cutoff the coefficients are decreasing and
bounded by \(Cj^{-1-u}\), with sum \(O_M(L)\).
Sum absolutely up to \(1/b\) or the cutoff, whichever comes
first, using \(j^{-u}\le C_M H\). For the remaining terms
use partial summation and the \(O(1/b)\) bound on partial
cosine sums. This gives \eqref{e:logcontrol}.
Together with \eqref{e:ends} it gives uniform control of
the endpoint integrals after division by \(H\). Explicitly
one can integrate the level sets of
\(\min\{L/H,1+|\log b|\}\) above level \(R\).
The power terms in \eqref{e:ends} give \(O(\ee^{-cR})\).
The extra mass costs at most \(C(L/H)L^{-1/(1-q)}=o(1)\).
The same control holds for \(m\). Since \(\int P\,dm=0\),
weak convergence on the interior proves the claim.

\subsection{The low-frequency sum}
Put \(f_q(v)=(1+v^2)^q-v^{2q}\), \(f=f_{1/2}\), and
\[
 I=\int_0^\infty(f(v)-\id_{v\le1})\,\frac{\dd v}{v}.
\]
With \(A=1/(\pi\tau)\),
\begin{align}
 \tr g(T_m)
 &=\pi^{-1-u}\sum_{j\ge1}(j')^{-1-u} f_q(j'/A)\notag\\
 &=L+\frac{\gamma_{\rm E}+\log(4/\pi)}{\pi}
       +\frac{\delta^u}{\pi}(I-\log M)+o(H).
       \label{e:lowsecond}
\end{align}
To verify the second line, the sum of \((j')^{-1-u}\)
up to \(j'\le A\) is
\[
 \frac{1-A^{-u}}{u}+\gamma_{\rm E}+2\log 2+o(1).
\]
After subtracting the integral from one to \(A\), the
unit-interval errors are uniformly summable for \(u\)
near zero by the derivative bound. At zero the constant
follows from the odd harmonic sum. The remaining sum,
multiplied by \(A^u\), is a midpoint Riemann sum tending to
\(I\). Its summand as a function of \(v=j'/A\), with the
mesh factored out, is bounded near zero and \(O(v^{-2})\)
at infinity, since \(2q=1+u\). Finally use
\(\pi^{-u} A^{-u}=M^u\delta^u\).

\subsection{The high-frequency integral}
Write \(\sigma_*(z)=\pi^2/\sinh^2(\pi z)\). We show that if
\(\nu\) converges weakly to \(m\), then
\begin{equation}\label{e:highsecond}
 \limsup \delta^{-u}\tr h_{\tau,q}(K_\delta[\nu])
 \le H_M=\int_0^\infty\int_\R
 h_{M,1/2}(\ee^{-2s}\sigma_*(z))\fm\,\dd s .
\end{equation}
There is equality in the limit for \(\nu=m\).
Use the identity
\(\delta^{-u}h_{\tau,q}(\delta^2 y)=\delta h_{M,q}(y)\)
and the bound \(h_{M,q}(y)\le C_M y^{1/4}\), which follows
from \(h_{M,q}(y)\le\min(y^q,M^{2q})\).

Partition \(s=-\log t=\delta x\) into intervals of fixed
length \(l>0\). Their masses \(m_j\) converge to
\(\ee^{-jl}(1-\ee^{-l})\) for each \(j\ge0\).
Split the positive covariance as in \eqref{e:sum}, replacing
\(\ee^{-s}\) by \(\ee^{-jl}\) on the \(j\)th interval.
Apply the construction of Lemma~\ref{l:local} with period
\(P=l/\delta+1\) to the conditional probability. The
correction there has bounded \(1/4\)-power sum. After
scaling, the cost of all corrections is at most
\[
 C_M\delta^{1/2}\sum_{j\ge0}(m_j\ee^{-jl})^{1/4}
    =O_{M,l}(\delta^{1/2}).
\]
The nonzero modes have scaled cost on this interval at most
\[
 \delta P\int_\R
 h_{M,q}\left(\frac{m_j\ee^{-jl}}{\delta P}
                         \frac{\sigma_\theta(z)}{\delta}\right)\fm
\]
by the decreasing Riemann sum bound.
Use \(\sigma_\theta/\delta\le\sigma_*\), convergence off
zero, and integrability of \(\sigma_*^{1/4}\). The sum over
\(j\) is dominated for fixed \(l\) by a geometric series.
In the resulting sum the multiplier of \(\sigma_*\) is
\(\ee^{-2jl}(1-\ee^{-l})/l\). Let \(l\downarrow0\) to
obtain the upper bound by dominated convergence.

For the lower bound with \(\nu=m\), in Lebesgue \(x\)
coordinates the convolution in \eqref{e:k} is multiplied
on each side by \(\sqrt\delta\,\ee^{-\delta x}\).
Keep a fixed finite number of consecutive intervals from
the origin of length \(l/\delta\), removing the last unit
of each, and compress to their union. The off-diagonal
blocks between distinct intervals have uniformly bounded
\(1/4\)-power sums for fixed \(l\) and number of intervals.
Indeed each exponential in the expansion in
Lemma~\ref{l:local} has rank one between ordered intervals.
The slow exponential gives a bounded norm, and the separation
of one bounds the norms for the other rates by \(C_l\ee^{-j}\)
for \(j\ge1\). Thus dropping these blocks has scaled cost
\(O(\delta^{1/2})\).

On the \(j\)th remaining interval replace the two weights
by their lower bounds \(\sqrt{\delta}\,\ee^{-(j+1)l}\).
This decreases eigenvalues, by diagonal contraction.
For a compression of a positive convolution, a concave
trace function is bounded below by the trace of the
compressed function of the convolution. Apply scalar Jensen
on an eigenbasis of the compression, including its kernel.
The latter trace is the interval length times the integral
of the function of the Fourier multiplier by Plancherel.
Here the scaled lower bound on each block is
\[
 (l-\delta)\int_\R h_{M,q}
 \left(\ee^{-2(j+1)l}\sigma_\theta(z)/\delta\right)\fm .
\]
Let \(\delta\downarrow0\), then increase the number of
intervals and let \(l\downarrow0\). This proves equality
for the uniform probability in \eqref{e:highsecond}.

\subsection{Cancellation}
Use \(h_{M,1/2}(y)=\sqrt y\,(1-f(M/\sqrt y))\).
As \(A\to\infty\),
\begin{equation}\label{e:aux}
 \int_0^\infty\frac{1-f(A\sinh v)}{\sinh v}\dd v
       =\log(2A)-I+o(1).
\end{equation}
Indeed the integral with numerator
\(\id_{A\sinh v>1}\) is \(\operatorname{arsinh} A\).
For the difference substitute \(w=A\sinh v\). Its
integrand is
\(-[f(w)-\id_{w\le1}]/(w\sqrt{1+(w/A)^2})\).
This proves \eqref{e:aux}. In \eqref{e:highsecond}
put \(v=\pi|z|\) and \(A=M\ee^s/\pi\). Integrating
\eqref{e:aux} against \(\ee^{-s}\dd s/\pi\) gives
\[
 H_M=\frac{\log M+\log(2/\pi)+1-I}{\pi}+o(1)
       \qquad(M\to\infty).
\]
The terms \(I\) and \(\log M\) cancel against those in
\eqref{e:lowsecond}. Use \(\mu\) for the upper bound and
\(m\) for the lower bound. Equations \eqref{e:gerror},
\eqref{e:tang2} and \eqref{e:highsecond} show that the
limsup of the absolute error in \eqref{e:second} divided
by \(H\) is \(O(1/M)+o_{M\to\infty}(1)\). This proves
\eqref{e:second}, also for the uniform test. Proposition
\ref{p:compare} transfers it to \(\Rq\) and \(\Dn\).

\section{The Brownian maximizer}\label{s:measure}

\subsection{Uniqueness and support}
Let \(1/2<q<1\). Compactness and Lemma~\ref{l:brown} give
a maximizer. The function \(\tr T^q\) is strictly concave on
positive operators with finite objective. To see strictness,
use an eigenbasis of an interior convex combination, and apply
scalar concavity first to the two diagonal entries and then
to each spectral measure. Equality would make every basis
vector a common eigenvector with equal eigenvalues. The map
\(\mu\mapsto \Tmu\) is injective on probabilities. Its kernel
on \(L^2[0,1]\) is \(\mu([\max(x,y),1])\), which determines
the tail almost everywhere, hence the distribution on
\((0,1]\) and the remaining mass at zero. This proves uniqueness.

Suppose that an open interval is missed by the support.
Pick \(t\) in its interior. The projection of \(h_t\)
onto the kernel of \(\Tmu\) is nonzero, since all the vectors
from the support are constant on this interval. For a positive
operator \(R\) and a vector \(v\), one has
\begin{equation}\label{e:kernelgain}
 \tr(R+vv^*)^q-\tr R^q\ge\|P_{\ker R}v\|^{2q}.
\end{equation}
Indeed in finite dimension the determinant lemma in the
scalar log integral for the power gives the difference as
\[
 \frac{q\sin(\pi q)}{\pi}\int_0^\infty
   u^{q-1}\log\big(1+v^*(R+uI)^{-1}v\big)\dd u .
\]
The scalar identity follows by integration by parts.
Retain just the kernel projection inside the logarithm.
The general case with finite \(\tr R^q\) follows by
compression to leading eigenvectors and the kernel
component of \(v\), using min--max for the positive term.
With \(R=(1-\eps)\Tmu\) and \(v=\sqrt\eps h_t\), the gain
is at least \(c\eps^q\) against a loss \(O(\eps)\).
This contradicts maximality. Full support also implies
\(B_q>1\), by comparison with the point mass at one.

\subsection{Transposition}
Take a nonincreasing quantile \(Q\) with distribution \(\mu\)
and form the integral operator \(U\) on \(L^2[0,1]\)
with kernel \(\id_{x<Q(y)}\). Then
\[
 UU^*=\Tmu,\qquad U^*U=T_{\widetilde\mu},
\]
where \(\widetilde\mu\) is the distribution of
\(v(x)=\mu((x,1])\) under Lebesgue measure. This follows
by taking vertical and horizontal sections. At the maximum,
uniqueness gives \(\widetilde\mu=\mu\). A jump of \(v\)
would omit an open interval from the support of its distribution.
The same argument at the ends excludes atoms at zero and
one. Thus \(v\) is continuous and strictly decreasing,
with \(v(0)=1,\ v(1)=0\). The tail of the law of \(v\) is
its inverse, so that \(v=v^{-1}\).

\subsection{The two weak limits}
As \(q\downarrow1/2\), take \(\delta\) sufficiently small
depending on \(q\) that \(\delta^{2q-1}=o(2q-1)\) and the
right side of \eqref{e:bcost} is \(o(1)\). By
\eqref{e:second} this gives the first expansion in
\eqref{e:both}. The optimizing measure \(\mu_q\) is then a
near maximizer for \(K_\delta\). The allocation argument
proves its convergence to the uniform law. As \(q\uparrow1\)
the Brownian objective tends uniformly to
\(\int t\,\dd\mu(t)\) by the common eigenvalue bound.
The unique maximizer at one gives the other weak limit.
For fixed \(q>1/2\), the equivalence for extremizing tests
in Theorem~\ref{t:prob} follows directly from compactness,
continuity, uniqueness and \eqref{e:bcost}.

\subsection{Finite grids}
Let \(B_{q,n}\) be the maximum on the grid \(i/n,\ 1\le i\le n\).
Then
\begin{equation}\label{e:grid}
 B_{q,n}\le B_q\le B_{q,n}+C_q n^{1-2q}\qquad(q>1/2,\ q\le1).
\end{equation}
Project onto the step functions of Lemma~\ref{l:brown}.
Removing the off-diagonal blocks increases the trace power,
by averaging with the sign change on the orthogonal complement.
Each projected vector is a convex combination of the two
neighboring grid vectors, including \(h_0=0\). The outer
product is bounded by the same combination of their outer
products, and any mass at zero can be moved to one.
The complementary compression has trace at most \(1/(4n)\).
Estimate the first \(n\) terms by concavity and the rest by
Lemma~\ref{l:brown}.

There is also a finite check on the optimization. Put
\(T=\sum_i p_i h_{i/n} h_{i/n}^*\) with all \(p_i>0\)
summing to one and let \(F=\tr T^q\). On the step subspace,
\(T\) is invertible. The tangent inequality gives
\begin{equation}\label{e:tangent}
 F\le B_{q,n}\le(1-q)F+
       q\max_i h_{i/n}^* T^{q-1}h_{i/n}.
\end{equation}
For \(q=3/4\), the two numerical bounds agree to six
decimals at \(1.008917\) for \(n=2\) and \(1.045407\)
for \(n=12\). These numbers concern the grids in
\eqref{e:tangent}. The continuum error in \eqref{e:grid}
is separate.

\section{The excess over the scalar norm}\label{s:near}

The quantity \(\theta^q\) in \eqref{e:Schur} is attained at
\(a=b=1\). To measure the advantage of matrices define
\[
 \Nq=\Sq/\theta^q .
\]
For use in this section extend the notation to \(\delta=0\)
by \(\theta=1,\ N_q(0)=B_q\), the limit from positive \(\delta\).
The multiplier of the linear function itself has norm one.
We work with \(1/2<q<1\).
For \(0\le t<1\) put
\begin{equation}\label{e:w}
 a(t)=K_\delta(t,1)/\theta,\quad c(t)=1-a(t)^2,\quad
 w(t)=\frac{2(t-a(t)^2)}{1-a(t)^2},\quad
 W_\delta=\sup_{t<1} w(t).
\end{equation}
For \(\delta=0\) these formulas give \(a=t,\ w=2t/(1+t)\).

Let \(E_\nu\) denote the integral operator on \(L^2(\nu)\)
with kernel \(E(x,y)=\ee^{-|x-y|/2}\). It has trace one for
every probability \(\nu\) on \(\R\). For a positive trace-one
operator set \(H(T)=-\sum_j\lambda_j(T)\log\lambda_j(T)\),
with \(0\log0=0\). For \(h>0\) define
\begin{equation}\label{e:Z}
 \log Z(h)=\sup_\nu
 \left\{H(E_\nu)-h\int\cosh x\,d\nu(x)\right\},
\end{equation}
where the probability has finite integral of \(\cosh x\).

\begin{thm}\label{t:joint}
Put \(r=1-q,\ L_0=\log(2)/r,\ \lambda=\sqrt{2\delta}/r\).
As \(r\downarrow0,\ \delta\to0\),
\begin{equation}\label{e:joint}
 \Nq-1\sim
 \begin{cases}
  2r\,2^{-1/r}\min\{L_0,\log(r^2/\delta)\},&\lambda\to0,\\
  2r\,2^{-1/r} Z(h),&\lambda\to h\in(0,\infty),\\
  r(W_\delta/2)^{q/r},&\lambda\to\infty .
 \end{cases}
\end{equation}
The first line includes \(\delta=0\), with the second
argument of the minimum then infinite. The last line can
be attained asymptotically by two points. The maximum in
\eqref{e:Z} exists and is unique. Its probability is even
and has full support. Furthermore
\begin{equation}\label{e:endsZ}
 Z(h)\sim 2\log(1/h)\quad(h\downarrow0),\qquad
 Z(h)\sim\ee^{-h}\quad(h\to\infty).
\end{equation}
\end{thm}

In particular this theorem completes \eqref{e:both}.
The last line of \eqref{e:joint} uses the actual maximum
in \eqref{e:w}. Although \(W_\delta=1-\sqrt{2\delta}+O(\delta)\),
the \(O(\delta)\) term can matter in the exponent.
Sections~\ref{s:near}--\ref{s:last} prove the theorem.

\subsection{Removing one direction}
Choose a family \(e_t\) with Gram kernel \(K_\delta/\theta\),
so \(\|e_t\|^2=t\), and put \(e=e_1\). For \(t<1\) define
\[
 f_t=\sqrt{2/c(t)}\,(e_t-a(t)e),\qquad
 \|f_t\|^2=w(t).
\]
We will use \(t\le a(t)\le\sqrt t\), whence, writing \(d=1-t\),
\begin{equation}\label{e:wc}
 d\le c(t)\le2d,\qquad 0\le w(t)\le1,\qquad
 2d/c(t)=2-w(t).
\end{equation}
The upper bound on \(a\) is Cauchy--Schwarz. For \(\delta>0\)
and \(0<t<1\), put \(u=-\log t\). Then
\begin{equation}\label{e:a}
 \theta(a-t)=\delta t-\frac{d}{\ee^{u/\delta}-1}\ge0
\end{equation}
by convexity of the exponential.

For any probability \(\mu\) put
\[
 D_\mu=\int e_te_t^*d\mu(t),\quad b=\int c\,d\mu,\qquad
 d\nu=c\,d\mu/b,\quad F_\nu=\int f_tf_t^*d\nu(t)
\]
with \(c(1)=0\). When \(b=0\) the objective is one and
we omit \(\nu\). As in \eqref{e:var}, \(\Nq\) is the
supremum of \(\tr D_\mu^q\).

\begin{lem}\label{l:pinch}
Let \(T=\tr F_\nu^q,\ z=2^{-q/r}T^{1/r}\). Then
\begin{equation}\label{e:pinch}
 \tr D_\mu^q\le (1-b)^q+(b/2)^q T\le(1+z)^r .
\end{equation}
Conversely, start with a probability \(\nu\) on \([0,1)\)
and put \(b=z/(1+z)\). If \(m=b\int c^{-1}d\nu\le1/4\),
the probability \(b\,d\nu/c+(1-m)\delta_1\) satisfies
\begin{equation}\label{e:unpinch}
 \tr D_\mu^q\ge(1+z)^r-(2bm)^q .
\end{equation}
\end{lem}

\begin{proof}
The two diagonal blocks of \(D_\mu\) with respect to
\(\C e\) and its orthogonal complement are \(1-b\)
and \((b/2)F_\nu\). Removing the other blocks increases
the trace power. Maximizing this bound in \(b\) gives
\eqref{e:pinch} at \(b=z/(1+z)\).

For the converse the off-diagonal vector has squared norm
at most \(mb\) by Cauchy--Schwarz on \(t<1\). The first
diagonal entry exceeds the norm of the second block by at
least \(1/2\), since \(b\le m\). The largest eigenvalue
therefore exceeds \(1-b\) by at most \(2mb\), by the
two-by-two norm bound. The eigenvalues of the second block
interlace those of \(D_\mu\). Its counting function minus
that of \(D_\mu\) with the first eigenvalue removed takes
values in \([0,1]\) and has integral at most \(2mb\)
by equality of traces before and after removing the
off-diagonal blocks. Its integral against \(q x^{q-1}\dd x\)
is thus at most \((2mb)^q\), by filling the initial interval.
This proves \eqref{e:unpinch}.
\end{proof}

We will apply \eqref{e:unpinch} with \(z\to0\),
\(z^{-r}=O(1)\) and \(m=o(r)\). Then
\((2bm)^q=o(rz)\), since \(m^q/r=(m/r)^q r^{-r}\to0\).
The upper and lower estimates both give excess
\((1+o(1))rz\) for the constructed probability.

\subsection{The cost of a point}
Uniformly for small \(\delta>0\),
\begin{align}
 1-w(t)&\asymp \min(1,d+\delta/d),\label{e:loss}\\
 w(t)&\le C d/\delta\qquad(d\le\delta).\label{e:small}
\end{align}
Here and below \(\asymp\) denotes bounds in both directions
by fixed positive constants. Put \(\rho=(t-a^2)/d\).
Then \(w=2\rho/(1+\rho)\) and
\(1-\rho=d+(a-t)(a+t)/d\). For \(d\le1/2\),
\(u\ge d\) and \(\ee^v-1\ge v(1+v/2)\) show that the
right side of \eqref{e:a} is at least
\[
 \delta\left(\frac{d}{2\delta+d}-d\right)
     \ge c_0\frac{\delta d}{\delta+d}.
\]
The upper bound \(\theta(a-t)\le\delta\) suffices in the
other direction. For \(d>1/2\) use \(1-\rho\ge d\).
This proves \eqref{e:loss}. Also
\[
 \theta\|e_t-e\|^2=d\coth(u/(2\delta))+\delta d-2\delta .
\]
For \(d\le\delta\) the bound \(\coth z\le 1/z+Cz\)
and \(d/u=1-d/2+O(d^2)\) give \(O(d^2/\delta)\).
Projection onto \(e^\perp\) and \eqref{e:wc} prove
\eqref{e:small}.

Write \(a_0=\sqrt{2\delta}\). On each fixed compact interval
of the coordinate \(x=\log(d/a_0)\) one has uniformly
\begin{equation}\label{e:localw}
 w(t)=1-a_0\cosh x+O(\delta),\qquad
 \ip{f_s}{f_t}=E(x,y)+o(1),\qquad 1-s=a_0\ee^y .
\end{equation}
Indeed \eqref{e:a} gives
\(1-w=d/2+\delta/d+O(\delta)\). For the second formula
the kernel \(K_0-K_\delta\) is positive with diagonal
at most \(\delta\), so all its entries are bounded in
modulus by \(\delta\). After projection, the numerator
\(K_\delta(t,s)/\theta-a(t)a(s)\) is
\(\min(1-t,1-s)-(1-t)(1-s)+O(\delta)\).
Divide by \(\sqrt{c(t)c(s)}/2\), using \eqref{e:wc}.
By \eqref{e:small} the maximum for \(\delta>0\) is attained,
and \eqref{e:loss} places its coordinate in a fixed compact
interval. Thus \(W_\delta=1-a_0+O(\delta)\), and every
maximizing coordinate tends to zero.

\section{Estimates in the logarithmic coordinate}\label{s:log}

Use the coordinate \(\log d\) or any translate of it.
We use \(\nu\) also for the probability in this coordinate.
For a subset \(I\) of the coordinate interval define
\[
 U(I)=\sup_{\nu(I)=1}(\tr F_\nu^q)^{1/r},
\]
with value zero on the empty set. This is subadditive over
countable partitions. Indeed for masses \(p_j\) in the pieces,
subadditivity of the trace power and scalar H\"older give
\begin{equation}\label{e:U}
 \tr F_\nu^q\le\sum_j p_j^q U(I_j)^r
           \le\left(\sum_j U(I_j)\right)^r .
\end{equation}

\subsection{Comparison with the exponential kernel}
On \(L^2(\nu)\) the Gram operator of \(f_t\) satisfies
\begin{equation}\label{e:exp}
 [\ip{f_s}{f_t}]\le D_v E_\nu D_v,\qquad
 v(t)=\sqrt{(2-w(t))/\theta},
\end{equation}
where \(D_v\) is multiplication. Projecting \(e_t-e\)
onto \(e^\perp\) decreases Gram matrices. Before projection
use \(K_\delta\le K_0\) on the differences. The Gram matrix
of \(h_t-h_1\) has entries \(\min(1-t,1-s)\). Dividing
by \(\sqrt{(1-t)(1-s)}\) gives \(E\) in log coordinates.
The other factors follow from \eqref{e:wc}.

For \(s>1/2\) set
\begin{equation}\label{e:j}
 J_s^E=\int_\R(z^2+1/4)^{-s}\fm
       =\frac{4^{s-1}\Gamma(s-1/2)}{\sqrt\pi\Gamma(s)} .
\end{equation}
The beta integral and duplication formula give
\(J_1^E=1,\ (J_s^E)'|_{s=1}=0\).
For \(1/2<s<1\), a probability on an interval of length \(L\)
satisfies
\begin{equation}\label{e:Elocal}
 \tr E_\nu^s\le (L+1)^{1-s}J_s^E+C_s.
\end{equation}
Use period \(L+1\) as in Lemma~\ref{l:local}. The sum of
the nonzero translates is bounded of rank at most two,
and the zero frequency contributes at most \(4^s\).

\begin{lem}\label{l:I}
Fix \(1/2<s<1\). For \(q>s\) and \(\theta\ge1/2\),
every interval \(I\) of length \(L\) satisfies
\begin{equation}\label{e:rough}
 U(I)\le C_s(1+L)
        \big(\sup_I w\big)^{1/r-1/(1-s)} .
\end{equation}
Along any sequence with \(q\uparrow1,\ \delta\to0,\ L\to\infty\)
and \(\sup_I(1-w)=o(1)\), one has
\(U(I)\le(1+o(1))L\). If \(\sup_I(1-w)=o(r)\),
the uniform probability on \(I\) gives
\((\tr F_\nu^q)^{1/r}\sim L\).
\end{lem}
\begin{proof}
Interpolate the power sums at orders \(s\) and one. Then
\begin{equation}\label{e:interpolate}
 (\tr F_\nu^q)^{1/r}
 \le (\tr F_\nu)^{1/r-1/(1-s)}
        (\tr F_\nu^s)^{1/(1-s)} .
\end{equation}
Use \(\tr F_\nu=\int w\,d\nu\) and
\(\tr F_\nu^s\le\|v\|_\infty^{2s}\tr E_\nu^s\)
by \eqref{e:exp}. This proves \eqref{e:rough}. If
\(\sup_I(1-w)=o(1)\), the limsup of \(U(I)/L\) is at most
\((J_s^E)^{1/(1-s)}\). Let \(s\uparrow1\) in
\eqref{e:j}.

For the lower bound fix \(\gamma>0\). For the uniform
probability,
\[
 \tr E_\nu^{1+\gamma}\le L^{-\gamma}J_{1+\gamma}^E .
\]
In Lebesgue coordinates \(L E_\nu\) is the compression to
\(I\) of convolution with \(\ee^{-|\cdot|/2}\). Apply
scalar Jensen to the spectral measure of this convolution
at each unit eigenvector of the compression and sum.
The trace of the compressed power is \(LJ_{1+\gamma}^E\),
by Plancherel for the half power.
Interpolating the trace at order one gives
\[
 (\tr F_\nu^q)^{1/r}
 \ge (\tr F_\nu)^{1/r+1/\gamma}
      (\tr F_\nu^{1+\gamma})^{-1/\gamma}.
\]
The first factor tends to one. By \eqref{e:exp} the liminf
after division by \(L\) is at least
\((J_{1+\gamma}^E)^{-1/\gamma}\). Let \(\gamma\downarrow0\).
\end{proof}

\subsection{Control away from the maximum}
Suppose first \(\delta>0\), and use \(x=\log(d/a_0)\).
On a unit interval \(I\) with \(d\ge\delta\), equations
\eqref{e:loss} and \eqref{e:rough} give for small \(r\)
\begin{equation}\label{e:outside}
 U(I)\le C\exp\big(-c_1\lambda\inf_I\cosh x\big).
\end{equation}
Here \(d+\delta/d\le2\) and is comparable to
\(a_0\cosh x\). On \(d<\delta\) the sum of \eqref{e:rough}
over all unit intervals is \(O(\ee^{-c_2/r})\). Use
\(w\le1-c_3\) for a fixed number of intervals next to
\(\delta\), and then \eqref{e:small}, which decreases
geometrically. All these estimates apply also to shorter
end intervals.

A second cutoff will account for the constraint that \(\mu\)
has total mass one. For \(0<D<1\) put
\(I_D=\{d\ge D\}\) in log coordinates. Uniformly for
small \(r,\delta\), including \(\delta=0\),
\begin{equation}\label{e:cut}
 \Nq\le \left(1+2^{-q/r}U(I_D)\right)^r+C D^q .
\end{equation}
In the first inequality of \eqref{e:pinch}, split the
second block at \(D\). On
\(D\ee^{-j-1}<d\le D\ee^{-j}\) its contribution to the
trace power is at most \(C (D\ee^{-j})^q\) by
\(b\,d\nu=c\,d\mu\), \eqref{e:wc} and \eqref{e:rough}.
Sum over \(j\ge0\). For \(d\ge D\) one may increase the
first diagonal entry by moving all discarded probability
to \(t=1\), and apply the scalar maximization in
\eqref{e:pinch}.

\subsection{The entropy maximum}
For each fixed \(s\in(1/2,1)\), splitting into unit intervals
and using \eqref{e:Elocal} gives
\[
 \tr E_\nu^s\le C_s\sum_{j\in\mathbb Z}
    \nu([j,j+1))^s
 \le C'_s\left(\int\cosh x\,d\nu(x)\right)^s.
\]
Use a common Gram representation to split the covariance,
and apply H\"older to the masses weighted by \(\ee^{|j|}\).
Jensen with weights the eigenvalues gives
\(H(E_\nu)\le\log(\tr E_\nu^s)/(1-s)\).
Thus a maximizing sequence in \eqref{e:Z} has bounded
\(\cosh\) moment and is tight. Use the continuous unit
vectors
\[
 g_x(y)=\ee^{(y-x)/2}\id_{y\le x}\in L^2(\R),\qquad
 G_\nu=\int g_xg_x^*d\nu(x).
\]
Their Gram kernel is \(E\). Under tight weak convergence
\(G_\nu\) converges in trace norm by compact truncation.
On sets of bounded \(\cosh\) moment the entropy is continuous
since \(|v\log v|=o(v^s)\) at zero and the \(s\)-power sums
are uniformly bounded. The cost is lower semicontinuous,
so the maximum exists. Compactly supported probabilities give
the same supremum by restriction and normalization.

The covariance is injective in the probability, since
\(g_y^*G_\nu g_y=\int\ee^{-|x-y|}d\nu(x)\) and the Fourier
transform of \(\ee^{-|\cdot|}\) never vanishes. Strict
concavity of entropy follows by the eigenbasis argument in
Section~\ref{s:measure}, using \(-v\log v\).
Uniqueness follows, and reflection gives evenness.

To verify full support, suppose an open interval is missed
and take \(x\) inside it. The restrictions to that interval
of the vectors from the support lie in the span of
\(\ee^{y/2}\). Thus \(m=\|P_{\ker G_\nu}g_x\|^2>0\).
Write \(G=G_\nu\) and \(D=(1-\eps)G+\eps g_xg_x^*\).
In an eigenbasis of \(G\), scalar Jensen for \(\log\)
and the scalar relative entropy inequality give
\(-\tr G\log D\ge H(G)\). Indeed the diagonal of \(D\)
is a probability vector, and \(\log u\le u-1\) proves
the scalar inequality. The order \(D\le G+\eps I\)
gives \(-g_x^*(\log D)g_x\ge m\log(1/\eps)-\log(1+\eps)\).
Use the resolvent integral for the logarithm with a positive
regularization and pass to the limit. Consequently
\[
 H(D)\ge (1-\eps)H(G)
       +\eps\{m\log(1/\eps)-\log(1+\eps)\}.
\]
The cost changes by \(O(\eps)\), a contradiction.

\section{Proof of the joint transition}\label{s:last}

\subsection{The long interval}
Suppose \(\lambda\to0\). Write
\(\ell=\min\{L_0,\log(r^2/\delta)\}\to\infty\), allowing
\(\delta=0\). Apply \eqref{e:cut} with
\(D=2^{-1/r}r^4\). In the region \(d\ge D\) consider
\begin{equation}\label{e:upperI}
 \max(\delta/r,D)\le d\le r .
\end{equation}
Its logarithmic length is
\(\min\{\log(r^2/\delta),L_0+3|\log r|\}\sim\ell\).
Here \(1-w=O(r)\). Lemma~\ref{l:I} gives an upper bound
\((1+o(1))\ell\) for \(U\) on this interval.
All remaining pieces together cost \(O(1)\) in \(U\).
Indeed, on the portions \(d>r\) or
\(\delta\le d<\delta/r\), take unit intervals in \(\log d\)
at distance \(j\) from the respective endpoint \(r\) or
\(\delta/r\). Equations \eqref{e:loss} and \eqref{e:rough}
give \(C\exp(-c_1\ee^j)\). For \(d<\delta\) use the bound
after \eqref{e:outside}. When \(\delta=0\), use
\(1-w=d/(2-d)\) and only the portion \(d>r\).
Since \(D^q=o(r\,2^{-1/r})\), \eqref{e:cut} proves the
upper estimate in the first line of \eqref{e:joint}.

For the lower bound take the uniform probability in
\(\log d\) on
\begin{equation}\label{e:lowerI}
 \ee^{\sqrt\ell}\max(\delta/r,2^{-1/r}r^{-4})
       \le d\le r\ee^{-\sqrt\ell}.
\end{equation}
Its logarithmic length is again asymptotic to \(\ell\).
Indeed replacing \(L_0\) by \(L_0-5|\log r|\) in the
minimum leaves an equivalent, and \(2\sqrt\ell=o(\ell)\).
Now \(1-w=o(r)\). Lemma~\ref{l:I} gives
\(T^{1/r}\sim\ell\) in Lemma~\ref{l:pinch}.
Since \(2^{-q/r}=2\cdot 2^{-1/r}\), we have
\(z\sim2\ell\,2^{-1/r}\), \(z^{-r}=O(1)\), and
\(m\le C\ell r^4=o(r)\) by the lower endpoint.
Equation \eqref{e:unpinch} proves the lower bound.

\subsection{The entropy scale}
Suppose \(\lambda\to h\in(0,\infty)\). Use
\(x=\log(d/a_0)\). If probabilities \(\nu\) on a fixed
compact interval converge weakly in this coordinate to
\(\nu_*\), then
\begin{equation}\label{e:entropy}
 \frac1r\log\tr F_\nu^{1-r}\ \longrightarrow\
             H(E_{\nu_*})-h\int\cosh x\,d\nu_*(x).
\end{equation}
Indeed the kernels converge uniformly by \eqref{e:localw}.
The eigenvalues converge individually, by the norm bound
on the kernel difference and weak convergence for the fixed
continuous kernel. The power sums at fixed \(1/2<s<1\)
are uniformly bounded by \eqref{e:exp} and \eqref{e:Elocal}.
For \(v\in[0,1]\),
\[
 v^{1-r}=v-rv\log v+O_s(r^2 v^s)
\]
for all sufficiently small \(r\). The entropy terms converge
by the same tail argument as in Section~\ref{s:log}, and
\(\tr F_\nu=1-rh\int\cosh x\,d\nu_*(x)+o(r)\).
This proves \eqref{e:entropy}.

On a fixed compact interval the limit passes through
the supremum by weak compactness. Outside \([-R,R]\),
the unit interval estimates \eqref{e:outside} and
\eqref{e:small} give
\(\lim_{R\to\infty}\limsup U(\{|x|>R\})=0\).
By \eqref{e:U} the unrestricted \(U\) therefore tends
to \(Z(h)\). This gives the upper estimate by
\eqref{e:pinch}. For each fixed compactly supported test
in \eqref{e:Z}, the converse construction has
\(m=O(2^{-1/r}/r)\) and \(z^{-r}=O(1)\). Use
\eqref{e:unpinch}, then take the supremum of these tests.

\subsection{A single residual point}
Suppose \(\lambda\to\infty\). We show that the unrestricted
\(U\) is asymptotic to \(W_\delta^{q/r}\). The point of
maximum weight gives the lower bound. For the upper bound
divide the estimates for \(U\) by \(W_\delta^{q/r}\).
The reciprocal factor is at most \(\ee^{C\lambda}\) by
\eqref{e:localw}. The total for \(d<\delta\) tends to zero
since \(\lambda=o(1/r)\). On \(d\ge\delta,\ |x|\ge R\)
the unit interval bounds sum to at most
\[
 C\sum_{j\ge0}\exp(C\lambda-c_1\lambda\cosh(R+j)),
\]
which tends to zero for large fixed \(R\).
For \(\eps\le|x|\le R\) with \(\eps>0\) fixed,
\eqref{e:localw} gives \(w/W_\delta\le1-c_\eps a_0\).
Equation \eqref{e:rough} again gives a vanishing ratio.

Finally, on \(|x|\le\eps\), \eqref{e:interpolate} bounds
the ratio by
\[
 W_\delta^{1-1/(1-s)}
 \sup_\nu(\tr F_\nu^s)^{1/(1-s)},\qquad 1/2<s<1 .
\]
Its upper limit tends to one as \(\eps\downarrow0\).
In fact the limiting kernel on this shrinking interval tends
uniformly to one, and a uniform power-sum bound at a fixed
\(s'\in(1/2,s)\) controls the tail at \(s\). This proves
the claim. For the maximizing point \(d\sim a_0\) we have
\(z=(W_\delta/2)^{q/r},\ z^{-r}=O(1)\), and
\(m=O(2^{-1/r}/a_0)=o(r)\). This proves the final line
of \eqref{e:joint} by Lemma~\ref{l:pinch}.

\subsection{The ends of the entropy scale}
To see \eqref{e:endsZ}, take any sequence \(h_j\) tending
to zero or infinity. For each fixed \(h_j\) put
\(\delta=h_j^2 r^2/2\). By the middle line of
\eqref{e:joint} we can choose \(r_j\downarrow0\) making
the relative error less than \(1/j\), and satisfying
\(r_j(h_j^2+|\log h_j|)<1/j\). If \(h_j\to0\), compare
with the first line. The minimum is then
\(\log(2/h_j^2)\sim2\log(1/h_j)\).
If \(h_j\to\infty\), compare with the last line and use
\((q/r_j)\log W_\delta=-h_j+o(1)\). This completes
Theorem~\ref{t:joint}.

\begin{cor}\label{c:tight}
Let \(\lambda\to h\in(0,\infty)\). Suppose a sequence of
probabilities in Lemma~\ref{l:pinch} satisfies
\[
 \frac{\tr D_\mu^q-1}{\Nq-1}\to1 .
\]
Then \(b\sim 2^{-q/r}Z(h)\), and the probabilities
\(c\,d\mu/b\) in the coordinate \(x=\log((1-t)/a_0)\)
converge weakly to the maximizing probability in \eqref{e:Z}.
\end{cor}
\begin{proof}
By \eqref{e:pinch} and the upper bound just proved,
\(T^{1/r}\to Z(h)\). For \(b=yz\) and \(y\) fixed
the middle expression in \eqref{e:pinch}, minus one and
divided by \(rz\), tends to \(y(1-\log y)\). Its maximum
occurs at \(y=1/(1+z)\) before passage to the limit.
Concavity in \(y\) and the strict limiting maximum at one
give \(b/z\to1\).

For the weak convergence split \(\nu\) into \([-R,R]\)
and its complement. In \eqref{e:U} use the actual values
of the \(1/r\) powers of the trace powers for the two
conditional probabilities, say \(A_1,A_2\), taking zero
for empty parts. Then
\[
 T\le p_1^q A_1^r+p_2^q A_2^r,\qquad
 A_1\le U(\R),\quad A_2\le U(\{|x|>R\}).
\]
To establish tightness let
\(\tau_R=\limsup U(\{|x|>R\})\), so \(\tau_R\to0\).
If \(p_2\ge\eta>0\) along a subsequence, replace the two
\(A_i\) by the fixed upper bounds \(Z(h)+\eps,\ \tau_R+\eps\)
for sufficiently late terms. For large \(R\) and small
\(\eps\) the scalar expression is decreasing on
\(p_2\ge\eta\). At \(\eta\) its \(1/r\) power tends to
\[
 \left(\frac{Z(h)+\eps}{1-\eta}\right)^{1-\eta}
 \left(\frac{\tau_R+\eps}{\eta}\right)^\eta ,
\]
which can be made less than \(Z(h)\). This proves tightness.

Pass to a weak limit \(\nu_*\) and use radii with
\(\nu_*(\{-R,R\})=0\). By \eqref{e:U},
\(\liminf A_1\ge Z(h)-\tau_R\).
For large \(R\), \eqref{e:entropy} thus gives an objective
at least \(\log(Z(h)-\tau_R)\) for the normalized restriction
of \(\nu_*\) to \([-R,R]\). The entropy bound in
Section~\ref{s:log} forces bounded \(\cosh\) moments of these
restrictions. Letting \(R\to\infty\) gives the maximum at
\(\nu_*\). Uniqueness finishes the proof.
\end{proof}

\section{Examples and questions}

\begin{ex}[Two residual points]\label{x:two}
At \(h=1\), put equal masses at \(x=\pm\log2\)
in \eqref{e:Z}. The two nonzero eigenvalues are \(3/4,1/4\)
and the cost is \(5/4\). Since the optimum has full support,
\[
 Z(1)>4\cdot3^{-3/4}\ee^{-5/4}=0.50274869\ldots .
\]
Take \(r=1/470,\ \delta=r^2/2\). For the original probability
use Lemma~\ref{l:pinch} with equal residual weights at
\(d=r/2,2r\) and the remaining mass at \(t=1\).
Direct diagonalization with 185 decimal digits of working
precision gives \(\tr D_\mu^q-1\) about
\(7.01986\cdot10^{-145}\). Dividing by \(2r\,2^{-1/r}\)
gives about \(0.502915\).
\end{ex}

\begin{ex}[A geometric mesh]\label{x:mesh}
Let \(x_j=1.14j,\ 0\le j<1440\) and give \(t_j=\ee^{-\delta x_j}\)
mass proportional to \(\ee^{-\beta\delta x_j}\). For
\(q=1/2,\ \delta=0.009\) the power sums for \(K_\delta\)
and \(K_0\) are approximately \(1.94171\) and \(2.48299\),
respectively. The continuous lower bound \(\Gq\) for
the supremum is about \(1.79690\). These values illustrate
the finite-scale difference between the two kernels.

At \(q=1/2\), use instead \(x_j=0.77(j+1/2)\) and mass
proportional to \(\ee^{-\delta x_j}\), starting at \(j=0\).
For \(n=\lceil14/(0.77\delta)\rceil\), subtracting
\(\log(1/\delta)/\pi\) from the power sum gives
\(0.44040,\ 0.43792,\ 0.43659\) at
\(\delta=0.020,\ 0.010,\ 0.005\). The constant for the
supremum is \(0.43519\) to five decimals. A fixed step in
\(x\) can introduce a discretization error.
\end{ex}

The twenty-three checks in \texttt{anc/} cover the Fourier
normalizations, weighted factorizations, integral comparisons,
interlacing, the two-point bounds and grid rounding. The large
matrix calculations and sine tests are numerical illustrations.
The proofs use no floating-point assumptions.

One question is to
identify the regularity and boundary behavior of the
Brownian maximizing probability. For the nonlinear power
difference, the error in \eqref{e:nonlin} can exceed the
excess in Theorem~\ref{t:joint}. The joint asymptotic
there concerns \eqref{e:Schur} only.

\section*{Contributions and AI assistance}
Rui Hao directed the research on Schur multipliers of fractional powers and selected the problems studied here.

ChatGPT and Codex assisted with the mathematical arguments, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}